\documentclass[11pt]{amsart}
\usepackage{amssymb,amsmath,amsthm,enumitem,xcolor}
\IfFileExists{lmodern.sty}{\usepackage[T1]{fontenc}\usepackage{lmodern}}{}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage[margin=1.15in]{geometry}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}

\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newtheorem{rem}[thm]{Remark}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\F}{\mathbf F}
\newcommand{\A}{\mathbf A}
\newcommand{\G}{\mathbf G}
\newcommand{\cR}{\mathcal R}
\newcommand{\cS}{\mathcal S}
\newcommand{\cW}{\mathcal W}
\newcommand{\cO}{\mathcal O}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\GSp}{\mathrm{GSp}}
\newcommand{\Gm}{\mathbf{G}_m}
\newcommand{\Frob}{\mathrm{Frob}}

\newcommand{\eps}{\varepsilon}
\newcommand{\Qbar}{\overline{\Q}}
\newcommand{\der}{\mathrm{der}}
\newcommand{\Gal}{\mathrm{Gal}}
\begin{document}
\title[Uniformity of reducibility and potential automorphy]{Uniformity of reducibility in compatible systems and potential automorphy}
\author{Luis Dieulefait}
\date{5 December 2026}
\begin{abstract}
Let $\cR=\{R_\lambda\}$ be a pure compatible system of Galois representations of a number field arising from geometry, and suppose that for one prime $p$ the representation $R_p$ is a direct sum $\rho\oplus\sigma$ of two representations with large image. It is not known in general that $\rho$ belongs to a compatible system, nor that the other members of $\cR$ are reducible. We prove that this is the case when the monodromy group is of type $\SL_m\times\SL_n$ or $\Sp_{2a}\times\SL_n$, $n\ge3$: under the stated determinant and rank hypotheses, every member of $\cR$ splits in the same way, the Frobenius polynomials of the corresponding summands agree on a set of places of density one, and they are potentially automorphic and form strictly compatible systems when the usual conditions of polarization and regularity hold. When $\cR$ is symplectic and the monodromy group is of type $\Sp_{2a}\times\Sp_{2b}$, where the formal character does not distinguish the reducible situation from an irreducible one, we prove that the following are equivalent: $\rho$ is potentially automorphic; the characteristic polynomials of Frobenius of $\rho$ have coefficients in a number field; one member $R_w$, with $w$ in a set of primes of density one defined by a hyperspecial image condition, has a subrepresentation of dimension $\dim\rho$ (equivalently, if $\cR$ is regular, is reducible); all members have one. In this symplectic criterion, no regularity assumption is needed when $\dim\rho=2$. No hypothesis is made on the restriction of $\rho$ to the decomposition groups above $p$.
\end{abstract}
\maketitle

\section{Introduction}

\subsection{The problem}
Let $F$ be a number field, $X$ a smooth projective variety over $F$, and $i\ge0$. The representations $H^i(X_{\overline F},\Q_\ell)$ form a compatible system. Suppose that for one prime $p$ there is a decomposition
\[H^i(X_{\overline F},\Qbar_p)^{\mathrm{ss}}=\rho\oplus\sigma.\]
The motivic expectation is that, after extending coefficients, the decomposition comes from algebraic correspondences and $\rho$ is a member of a compatible system $\{\rho_\ell\}$ with $\rho_\ell\subset H^i(X_{\overline F},\Qbar_\ell)^{\mathrm{ss}}$ for every $\ell$. For a general summand, the eigenvalues of Frobenius of $\rho$ are algebraic numbers of bounded degree, but the characteristic polynomials are not known to have coefficients in a number field, and the other members of the system are not known to be reducible. This is a serious obstacle if one wants to prove the automorphy of $\rho$ when the local behaviour of $\rho$ at $p$ is not under control, since the potential automorphy theorems for a single representation \cite{BLGGT} require conditions at $p$, whereas for a member of a compatible system one can move to a prime where the conditions hold.

In this paper we study this problem with the methods of independence of $\ell$ of algebraic monodromy groups, due to Serre, Larsen--Pink and Hui, combined with the potential automorphy theorem of \cite{BLGGT} at an auxiliary prime.

\subsection{The setting}\label{ss:setting}
Let $F$ be a number field and $E\subset\Qbar$ a number field. A \emph{geometric system of weight $r$ with coefficients in $E$} is a family $\cR=\{R_\lambda\}$ of continuous semisimple representations $R_\lambda\colon G_F\to\GL_N(E_\lambda)$, one for each finite place $\lambda$ of $E$, such that for a finite set $S$ of places of $F$:
\begin{itemize}
\item $R_\lambda$ is unramified outside $S$ and the places above the residue characteristic $\ell$ of $\lambda$, and for $v\notin S$, $v\nmid\ell$, the characteristic polynomial $P_v$ of $R_\lambda(\Frob_v)$ has coefficients in $E$ and is independent of $\lambda$;
\item each $R_\lambda$ is a subquotient of a representation $\bigoplus_jH^{i_j}(X_{j,\overline F},E_\lambda)(r_j)$, for a fixed finite collection of smooth projective varieties $X_j$ over $F$ with good reduction outside $S$ and integers $i_j,r_j$ independent of $\lambda$, with $i_j-2r_j=r$.
\end{itemize}
When $E=\Q$ we say \emph{geometric system}; the main example is $R_\ell=H^i(X_{\overline F},\Q_\ell)^{\mathrm{ss}}$, with $r=i$. Systems with $E\ne\Q$ appear as the parts of the cohomology cut out by correspondences. By \cite{De74} the roots of $P_v$ are Weil numbers of weight $r$; by \cite{Fa88} each $R_\lambda$ is de Rham above $\ell$, and crystalline at $v\mid\ell$, $v\notin S$, with Hodge--Tate weights in a range $[h_1,h_2]$ independent of $\lambda$. We say that $\cR$ is \emph{regular} if for every $\lambda$ and every embedding $F\hookrightarrow\overline{E_\lambda}$ the Hodge--Tate weights of $R_\lambda$ are distinct.

For each prime $\ell$ we fix an embedding $\imath_\ell\colon\Qbar\hookrightarrow\Qbar_\ell$; it induces a place $\lambda$ of $E$, and we write $R_\ell=R_\lambda\otimes_{E_\lambda}\Qbar_\ell$. In comparisons, we keep the distinguished embedding at $p$ fixed and allow every coefficient embedding at a comparison prime, including another embedding at $p$. We write $\G_\ell\subset\GL_{N,\Qbar_\ell}$ for the Zariski closure of $R_\ell(G_F)$, a reductive group, and $\G_\ell^\der$ for the derived group of its identity component. When $E=\Q$ we use the same notation for their natural $\Q_\ell$-forms.

We fix a prime $p$ and assume that
\[R_p=\rho\oplus\sigma\]
as representations of $G_F$ over $\Qbar_p$. For $v\notin S$, $v\nmid p$, let $Q_v\in\Qbar[x]$ be the polynomial such that $\imath_p(Q_v)$ is the characteristic polynomial of $\rho(\Frob_v)$; it divides $P_v$. Let $E_\rho\subset\Qbar$ be the field generated by the coefficients of all the $Q_v$.

Let $d=\dim\rho$. We say that $\rho$ is \emph{potentially automorphic} if there are a finite Galois extension $F'/F$, with $F'$ a CM or totally real field, and a regular algebraic, polarizable, cuspidal automorphic representation $\pi$ of $\GL_d(\A_{F'})$ such that $\rho|_{G_{F'}}$ is the $p$-adic representation attached to $\pi$ and $\imath_p$. Weakly and strictly compatible systems, and (totally odd) polarized representations, are understood in the sense of \cite[\S5.1, \S2.1]{BLGGT}. We use semisimple members throughout. Semisimplification preserves Frobenius polynomials and labelled Hodge--Tate multisets.

\subsection{Monodromy of type $A$ and of mixed type}
\begin{thm}\label{thm:A}
Let $\cR$ be a geometric system of weight $r$ with coefficients in $E$ over a number field $F$, and $R_p=\rho\oplus\sigma$ with $\dim\rho=m$, $\dim\sigma=n$. Assume that $m,n\ge2$, $m\ne n$, that the Zariski closures of $\rho(G_F)$ and $\sigma(G_F)$ contain $\SL_m$ and $\SL_n$, and that the Zariski closure of the image of $(\det\rho,\det\sigma)$ in $\Gm^2$ is a torus of dimension $1$. Then:
\begin{enumerate}
\item for every prime $\ell$ there is a unique decomposition $R_\ell=\rho_\ell\oplus\sigma_\ell$ into $G_F$-stable subspaces of dimensions $m$ and $n$; they are irreducible, $\G^\der_\ell=\SL(\rho_\ell)\times\SL(\sigma_\ell)$, and $\rho_p=\rho$;
\item there is a set of places $v$ of density one for which $Q_v\in E[x]$, and for every $\ell$ the characteristic polynomial of $\rho_\ell(\Frob_v)$ is $\imath_\ell(Q_v)$ for $v$ in a set of density one;
\item $\rho$ is potentially automorphic, and $\{\rho_\ell\}$ is a strictly compatible system, in each of the following cases:
\begin{itemize}
\item[(a)] $F$ is totally real, $m=2$, and $\det\rho=\eps_p^{-k}\eta$ with $k$ odd, $\eta$ of finite order and $\det\rho(c)=-1$ for every complex conjugation $c$;
\item[(b)] $F$ is an imaginary CM field, $\cR$ is regular, and for every $\lambda$ there is a character $\mu_\lambda$ such that $(R_\lambda,\mu_\lambda)$ is a totally odd polarized representation.
\end{itemize}
\end{enumerate}
\end{thm}

The condition on the determinants says that $\G_p$ is connected with centre of dimension one; it can be achieved after a finite extension if $(\det\rho)^n(\det\sigma)^{-m}$ has finite order and at least one determinant has infinite image, and in that case the decomposition in (1) descends to $F$ because $m\ne n$. Parts (1) and (2) require neither regularity nor polarization, but they give the compatibility of the $\rho_\ell$ only at a set of places of density one; that $\{\rho_\ell\}$ is a strictly compatible system is part of (3), and in case (b) part (3) applies equally to $\sigma$. In case (a), purity gives $k=r$, and $\det\sigma$, a de Rham character of a totally real field which is pure of weight $nr$, is the product of $\eps_p^{-nr/2}$ and a character of finite order; so $nr$ is even, and case (a) only occurs for $n$ even.

\begin{rem}\label{rem:vacuous}
If $E$ is totally real, the roots of $P_v$ are stable under $\alpha\mapsto q_v^r/\alpha$, hence $R_\lambda\cong R_\lambda^\vee\otimes\eps_\ell^{-r}$, and each of $\rho$, $\sigma$ is self-dual up to twist because $m\ne n$. This is incompatible with the hypotheses of Theorem~\ref{thm:A}, since the standard representation of $\SL_k$ is not self-dual for $k\ge3$. Thus Theorem~\ref{thm:A} concerns systems whose field of coefficients is not totally real, and it never applies to a complete cohomology group $H^i(X_{\overline F},\Q_\ell)$.
\end{rem}

The same method applies when one of the two summands is symplectic.

\begin{thm}\label{thm:mixed}
Let $\cR$ be a geometric system of weight $r$ with coefficients in $E$ over a number field $F$, and $R_p=\rho\oplus\sigma$ with $\dim\rho=2a$, $\dim\sigma=n$, $a\ge1$, $n\ge3$. Assume that the Zariski closure of $\rho(G_F)$ is contained in $\GSp_{2a}$, for some alternating form, and contains $\Sp_{2a}$, that the Zariski closure of $\sigma(G_F)$ contains $\SL_n$, and that the Zariski closure of the image of $(\nu,\det\sigma)$ in $\Gm^2$ is a torus of dimension $1$, where $\nu$ is the multiplier of $\rho$. Then:
\begin{enumerate}
\item for every prime $\ell$ there is a decomposition $R_\ell=\rho_\ell\oplus\sigma_\ell$ into $G_F$-stable subspaces of dimensions $2a$ and $n$, with $\rho_p=\rho$; the representation $\sigma_\ell$ is irreducible, and the image of $\G^\der_\ell$ in $\GL(\sigma_\ell)$ is $\SL(\sigma_\ell)$;
\item there is a set of places $v$ of density one for which $Q_v\in E[x]$, and for every $\ell$ the characteristic polynomial of $\rho_\ell(\Frob_v)$ is $\imath_\ell(Q_v)$ for $v$ in a set of density one;
\item if $F$ is an imaginary CM field, $\cR$ is regular, and for every $\lambda$ there is a character $\mu_\lambda$ such that $(R_\lambda,\mu_\lambda)$ is a totally odd polarized representation, then $\rho$ and $\sigma$ are potentially automorphic, and $\{\rho_\ell\}$ and $\{\sigma_\ell\}$ are strictly compatible systems.
\end{enumerate}
\end{thm}

For $a=1$ and $n\ne2$ this overlaps with Theorem~\ref{thm:A}. For $a\ge2$ we do not claim in (1) that $\rho_\ell$ is irreducible: inside $\rho_\ell$ the formal character does not distinguish $\Sp_{2a}$ from a product of smaller symplectic or orthogonal groups. But, in contrast with the purely symplectic case of Theorem~\ref{thm:B} below, the summand $\rho_\ell$ exists for every $\ell$ and $Q_v$ has coefficients in $E$ on a set of places of density one, with no further hypothesis: a summand of type $\SL_n$, $n\ge3$, always splits off uniformly. The field $E$ cannot be totally real. Indeed, duality up to a twist would have to preserve the unique constituent whose restriction to the derived group is not self-dual, namely the standard $\SL_n$ constituent.

\subsection{Symplectic monodromy}
The group $\SL_m\times\SL_n$ is an example where the formal character of the monodromy group determines the decomposition. This fails for $\Sp_{2a}\times\Sp_{2b}\subset\Sp_{2(a+b)}$: both groups have the same maximal torus and the same weights in the standard representation, so the formal character alone does not determine whether the representation is reducible. This is the case that occurs for $H^i$ with $i$ odd (Remark~\ref{rem:Hi}). There we prove that all the natural forms of the missing statement are equivalent.

Let $F$ be totally real. We say that a geometric system $\cR$ (with $E=\Q$) is \emph{symplectic of weight $r$} if $r$ is odd and each $R_\ell$ is the semisimplification of a representation of $G_F$ carrying a perfect alternating pairing with multiplier $\eps_\ell^{-r}$. Let $\cW$ be the set of primes $w$ such that $w\ge\max(2(N+1),h_2-h_1+2)$, $w$ is unramified in $F$ and does not lie below $S$, and the image of $R_w$ is hyperspecial in the sense of Theorem~\ref{thm:larsen}. By Larsen's theorem it has Dirichlet density one.

\begin{thm}\label{thm:B}
Let $\cR$ be a symplectic geometric system of odd weight $r$ over a totally real field $F$, and $R_p\otimes\Qbar_p=\rho\oplus\sigma$ with $\dim\rho=2a$, $\dim\sigma=2b$. Assume that $a\ne b$, that the Zariski closures of $\rho(G_F)$ and $\sigma(G_F)$ contain $\Sp_{2a}$ and $\Sp_{2b}$, and that $a=1$ or $\cR$ is regular. Then the following are equivalent:
\begin{enumerate}
\item $\rho$ is potentially automorphic;
\item $\rho$ is a member of a weakly compatible system of representations of $G_F$;
\item $E_\rho$ is a number field;
\item there is a prime $w\in\cW$ and an embedding $\Qbar\hookrightarrow\Qbar_w$ mapping $E_\rho$ into $\Q_w$;
\item there is a prime $w\in\cW$ such that $R_w\otimes\Qbar_w$ has a subrepresentation of dimension $2a$;
\item for every prime $\ell$ there is a decomposition $R_\ell\otimes\Qbar_\ell=\rho_\ell\oplus\sigma_\ell$ into $G_F$-stable subspaces of dimensions $2a$ and $2b$, where $\{\rho_\ell\}$ is a strictly compatible system with $\rho_p=\rho$;
\item there is a prime $w\in\cW$ such that the reduction $\overline R_w\otimes\overline{\F}_w$ has an irreducible constituent of dimension $2a$.
\end{enumerate}
If these conditions hold, then $Q_v\in\Q[x]$ for all but finitely many $v$. If $\cR$ is regular, they are also equivalent to each of the following:
\begin{enumerate}
\item[$(5')$] there is a prime $w\in\cW$ such that $R_w\otimes\Qbar_w$ is reducible;
\item[$(7')$] the reduction $\overline R_w\otimes\overline{\F}_w$ is reducible for all $w$ in a set of primes of positive upper Dirichlet density, for example for all sufficiently large $w$.
\end{enumerate}
\end{thm}

Here $\overline R_w$ is the semisimplified reduction of a stable lattice. For $w\in\cW$ the individual blocks in the proof have absolutely irreducible reduction. In the regular case, either every $R_\ell$ splits into summands of dimensions $2a$ and $2b$, and every reduction is reducible, or $\overline R_w$ is absolutely irreducible for every $w\in\cW$. In the first case both summands and their reductions are absolutely irreducible for $w\in\cW$.

We prove $(1)\Rightarrow(5)$ over a field of potential automorphy and obtain both (1) and (2) from (5) at an auxiliary prime. The implications $(2)\Rightarrow(3)\Rightarrow(4)$ follow from the definitions and Chebotarev. $(6)\Rightarrow(5)$ is trivial, and $(7)\Rightarrow(5)$ follows from Larsen's theorem; the converse $(5)\Rightarrow(7)$ is a by-product of the proof of $(5)\Rightarrow(1)$. The content is in $(4)\Rightarrow(5)\Rightarrow(1)$ and $(2)\Rightarrow(6)$. In words: \emph{the existence of a subrepresentation of dimension $2a$ in a single member $R_w$, $w\in\cW$, propagates to all the members}, and the only obstruction to the existence of a compatible system through $\rho$ is the possibility that the characteristic polynomials of $\rho$ generate an infinite extension of $\Q$. We do not know how to exclude this possibility in general. What is always true is that $E_\rho$ embeds in $\Q_p$ (Lemma~\ref{lem:Qp}).

For $a=1$ the theorem concerns a two-dimensional summand $\rho$ of an arbitrary symplectic geometric system, with no condition on Hodge numbers. For $a>1$ the regularity of $\cR$ is used to know that the constituents of $R_w$ are regular, and the theorem is to be compared with \cite{PT}; see (b) below.

The symmetry between the two summands also gives the following criterion for the complement.

\begin{cor}[Symmetry]\label{cor:sigma}
In the situation of Theorem~\ref{thm:B}, conditions $(1)$--$(7)$ for $\rho$ are equivalent to the following condition.
\begin{itemize}
\item[$(3')$] the characteristic polynomials of $\sigma$ have coefficients in a number field.
\end{itemize}
Condition $(2')$ that $\sigma$ belongs to a weakly compatible system always implies $(3')$. Suppose now that $(3')$ holds. The complementary representations $\sigma_\ell$ in (6) have common Frobenius polynomials outside a finite set. They form a weakly compatible system if and only if the labelled Hodge--Tate multisets of $\cR$ are independent of the coefficient place, after a common finite extension of coefficients. If $\cR$ is regular, conditions $(1)$--$(7)$ are also equivalent to $(2')$ and to the potential automorphy of $\sigma$.

\end{cor}
\begin{proof}
The polynomials $Q_v$ and $P_v/Q_v$ generate the same coefficient field, by monic division and $P_v\in\Q[x]$. Thus $(3')$ is $(3)$. Under (6), the complementary summands are de Rham and crystalline wherever $R_\ell$ is crystalline. Their common Frobenius polynomials are obtained by dividing those of $\cR$ by those of the system through $\rho$. At each embedding their Hodge--Tate multiset is the multiset difference between those of $R_\ell$ and $\rho_\ell$. The latter is independent of the coefficient place, giving the asserted criterion. In the regular case Theorem~\ref{thm:B} applies with the summands exchanged. The resulting system through $\sigma$ has the same Frobenius polynomials as the complementary summands, so its members agree with them by Chebotarev.
\end{proof}

For a complete cohomology group, de Rham comparison gives the required independence of the ambient Hodge--Tate multisets. For a nonregular system with $a=1$, the complementary summand can itself fail to be regular.

Theorems~\ref{thm:A} and~\ref{thm:B} give potential Hilbert modularity over a finite Galois totally real extension in dimension two, by \cite[Corollary~4.5.2]{BLGGT}. The original $p$-adic summand is de Rham, hence potentially semistable, and its two Hodge--Tate weights at each embedding are distinct because their sum is odd. Applying \cite[Theorem~9.1]{HtF} gives the following consequence.

\begin{cor}\label{cor:mod}
Let $\rho$ be of dimension $2$, as in Theorem~\ref{thm:A}(3)(a), or as in Theorem~\ref{thm:B} with $a=1$ and one of the conditions $(1)$--$(7)$. Suppose that $p\ge7$ and that the reduction $\overline\rho$ is modular and its restriction to $G_{F(\zeta_p)}$ is absolutely irreducible with non-dihedral projective image. Then $\rho$ is modular.
\end{cor}

\subsection{Relation with known results}
(a) If \emph{both} $\rho$ and $\sigma$ are potentially automorphic and remain irreducible on open subgroups, as in our applications, then each of them is a member of a weakly compatible system by the argument of \cite[Theorem 5.5.1]{BLGGT} (see also \cite{Tay02}, \cite{Die04}), and by the Brauer--Nesbitt theorem $\cR$ is the direct sum of the two systems. This is well known: it is the last step of the proof of \cite[Theorem 2.1]{PT}, and, read backwards, it is the method used to prove the irreducibility of automorphic Galois representations in work of Calegari--Gee, Xia and Hui \cite{CG13,CG17,Xi19,Hu23}. The potential automorphy of the summands is obtained there from \cite{BLGGT}, at primes where the summands are residually irreducible and Fontaine--Laffaille. Our results concern the case where nothing is assumed on $\rho$ and $\sigma$ at $p$, and, in Corollary~\ref{cor:sigma} and in $(1)\Rightarrow(6)$, the case where only one of the two summands is known to be potentially automorphic.

(b) For a pure, regular, totally odd polarized weakly compatible system over a CM or totally real field, \cite[Theorems~1.7 and~2.1]{PT} gives a decomposition into potentially automorphic systems, each irreducible at a set of primes of positive density. Identifying this decomposition at a given $p$ requires information about the irreducibility of the corresponding cuspidal Galois representations. Over a totally real or CM field, Hui proves irreducibility for all but finitely many coefficient places in dimension at most six \cite[Theorem~1.4(i)]{Hu23}. According to the corrigendum~\cite{CG17}, the main theorems of~\cite{CG13}, on irreducibility at all primes in dimensions four and five, remain unproved. For density one results in higher dimensions see~\cite{FW25}. For a fixed regular symplectic weakly compatible system of dimension six, apply Hui's theorem over a field where the finitely many systems supplied by Patrikis--Taylor are automorphic. Away from finitely many $p$, whenever the decomposition and monodromy hypotheses of Theorem~\ref{thm:B} hold at $p$, its two summands are the members of two of these systems. In particular its equivalent conditions then hold.

(c) In \cite[Theorem 1.7]{Hu20} it is proved, for a rational geometric system with connected monodromy satisfying Hui's Hypothesis~A, that a weakly compatible family of irreducible representations, Hodge--Tate at the coefficient prime, occurs in every member with the same multiplicity if it occurs in one. Hypothesis~A excludes $A_1$. The implication $(2)\Rightarrow(6)$ is a statement of this kind for factors of type $C$, including $A_1=C_1$. The notion of weak direct summand of \cite{BH25} is close to our use of the polynomials $Q_v$.

(d) For the system $H^i(X_{\overline F},\Q_\ell)$ of a complete smooth variety with connected monodromy, Hui proves in \cite[Theorem 1.2]{Hu18} that the conjugacy class of $\G_\ell\otimes\mathbf C$ in $\GL_{N,\mathbf C}$ is independent of $\ell$, under the hypothesis that for one prime every simple factor of the Lie algebra is of type $A_k$ with $k\notin\{1,2,3,5,7,8\}$, with at most one factor $A_4$. In particular the number and the dimensions of the irreducible constituents are then independent of $\ell$. So, for $m,n\notin\{2,3,4,6,8,9\}$, not both equal to $5$, the existence of the decomposition in Theorem~\ref{thm:A}(1) is, up to the difference between complete cohomology groups with rational coefficients and the systems with coefficients considered here, a case of Hui's theorem. What Theorem~\ref{thm:A} adds is an elementary argument for two standard blocks which is valid in all ranks, including $m=2$, the rationality and compatibility statements of part (2), and part (3). The mixed case of Theorem~\ref{thm:mixed} and the symplectic case of Theorem~\ref{thm:B} are outside the scope of that hypothesis.

\subsection*{Notation}
For a torus $T$, $X(T)$ is its character group. A \emph{weight} of a representation always means a weight with respect to a maximal torus. All representations of $G_F$ are continuous. For a place $v$ of $F$, $q_v$ is the cardinality of the residue field and $\Frob_v$ is a geometric Frobenius element; with this convention $H^i$ has weight $i$ and $\eps_\ell(\Frob_v)=q_v^{-1}$.

\section{Independence of $\ell$}

\subsection{Known results}
\begin{thm}\label{thm:serre}
Let $\{R_\lambda\}$ be a family satisfying the first condition of \S\ref{ss:setting}, with each $R_\lambda$ semisimple.
\begin{enumerate}
\item \cite{Se81} The group of connected components of $\G_\ell$, and the open subgroup of $G_F$ mapping to the identity component, are independent of $\ell$ and $\imath_\ell$.
\item \cite[Theorem 3.19, Remark 3.22]{Hu13} The formal bi-character of $\G_\ell$ is independent of $\ell$ and $\imath_\ell$: there are a torus $T$ over $\Z$, a subtorus $T'$ and a faithful representation of $T$ of dimension $N$ such that for every $\ell$, the base change to $\Qbar_\ell$ of $T'\subset T\to\GL_N$ is conjugate to $T^{\mathrm{ss}}_\ell\subset T_\ell\subset\GL_{N}$, where $T_\ell$ is a maximal torus of $\G_\ell$ and $T^{\mathrm{ss}}_\ell=(T_\ell\cap\G_\ell^\der)^\circ$.
\end{enumerate}
\end{thm}
These statements hold for every semisimple compatible system, not only for geometric ones; see \cite[Theorems 2.4 and 2.7]{Hu23} for systems with coefficients.

\begin{thm}[Serre; see {\cite[Theorem 2.2, Remark 2.3]{Hu20}}]\label{thm:tori}
Let $\cR$ be a geometric system with coefficients in $E$ such that $\G_\ell$ is connected for one, hence every, $\ell$. For each $\ell$ there is a proper closed subvariety $Y_\ell\subset\G_\ell$ such that for $v\notin S$, $v\nmid\ell$, with $R_\ell(\Frob_v)\notin Y_\ell$, the element $R_\ell(\Frob_v)$ is semisimple and the Zariski closure of the group it generates is a maximal torus $T_{v,\ell}$ of $\G_\ell$. The set of such $v$ has density one.
\end{thm}
In the Frobenius torus theorem the torus is initially the identity component of the closure of the powers of the semisimple part. When it is maximal, the entire Frobenius element centralizes it and hence belongs to it. This gives the formulation above. The eigenvalue conditions in Serre's theorem hold for geometric subquotients by purity, the unit property away from the residue characteristic, and the bounded set of normalized Newton slopes for the fixed cohomology groups. See also~\cite[\S3.5.2(iv)--(v)]{Hu23}.
For such $v$, let $\Gamma_v\subset\Qbar^\times$ be the group generated by the roots of $P_v$. The map sending a character $\chi$ to $\imath_\ell^{-1}(\chi(R_\ell(\Frob_v)))$ is an isomorphism $X(T_{v,\ell})\cong\Gamma_v$, and the weights of $T_{v,\ell}$ in $R_\ell$ correspond to the roots of $P_v$, with multiplicities. We use repeatedly that a set of places $v$ with $R_\ell(\Frob_v)$ in a closed, conjugation invariant subvariety of $\G_\ell$ containing no connected component has density zero \cite[Th\'eor\`eme 10]{Se81b}.

Let $\cR$ be as in Theorem~\ref{thm:serre}. For a prime $\ell$ let $R^{\Q}_\ell=\bigoplus_{\lambda\mid\ell}R_\lambda$, regarded as a representation over $\Q_\ell$ of dimension $N[E:\Q]$; its characteristic polynomials are the norms of the $P_v$, and they are rational. Let $\G^\Q_\ell$ be the Zariski closure of its image.

\begin{thm}[Larsen {\cite[Theorem~3.17]{La95}}]\label{thm:larsen}
For a set of primes $\ell$ of density one, the preimage in $\G^{\mathrm{sc}}_\ell(\Q_\ell)$ of the image of $R^\Q_\ell(G_F)\cap(\G^\Q_\ell)^\circ(\Q_\ell)$ in $\G^{\mathrm{ad}}_\ell(\Q_\ell)$ is a hyperspecial maximal compact subgroup, where $\G^{\mathrm{ad}}_\ell$ is the adjoint group of $(\G^\Q_\ell)^\circ$ and $\G^{\mathrm{sc}}_\ell$ its simply connected cover.
\end{thm}
For such $\ell$ we say that the image of $R_\ell$ is hyperspecial. The group $\G_\ell^{\mathrm{sc}}$ is then unramified: it is quasi-split and splits over an unramified extension of $\Q_\ell$.

\begin{lem}\label{lem:res}
Let $w\ge5$ be a prime such that the image of $R_w$ is hyperspecial, and let $V\subset R_w$ be a $G_F$-stable subspace over $\Qbar_w$ of dimension at least two such that the image of $\G_w^\der$ in $\GL(V)$ is $\SL(V)$, or $\Sp(V)$ for an alternating form on $V$. Then the image of $G_{F(\zeta_w)}$ in the reduction $\overline V$ of $V$ contains a subgroup which is the image of $\SL_d(k)$, $\SU_d(k)$ or $\Sp_d(k)$ in its standard representation, with $d=\dim V$ and $k$ a finite field of characteristic $w$. In particular $\overline V|_{G_{F(\zeta_w)}}$ is absolutely irreducible.
\end{lem}
\begin{proof}
The embedding $\imath_w$ gives a surjection $(\G^\Q_w)^\circ\otimes\Qbar_w\to\G_w^\circ$. Hence $\G^{\mathrm{sc}}_w\otimes\Qbar_w$ maps onto the image $\widehat H$ of $\G^\der_w$ in $\GL(V)$, and since $\widehat H$ is simple and simply connected, exactly one simple factor maps isomorphically onto $\widehat H$ and the others map trivially. That factor belongs to a $\Q_w$-simple factor of $\G^{\mathrm{sc}}_w$, of the form $\mathrm{Res}_{K/\Q_w}H'$ with $K/\Q_w$ unramified and $H'$ an unramified form of $\widehat H$ over $K$: $\SL_d$, an unramified unitary group $\SU_d$, or $\Sp_d$. A hyperspecial subgroup of $\G^{\mathrm{sc}}_w(\Q_w)$ is a product of hyperspecial subgroups of the factors, so by Theorem~\ref{thm:larsen}, for every $\delta$ in a hyperspecial subgroup $\Delta=\mathcal H(\cO_K)$ of $H'(K)$ there is $\gamma\in G_F$ such that $\gamma$ acts on $V$ as a scalar multiple of the image $\varphi(\delta)$ of $\delta$. Taking commutators, the image of $G_F$ in $\GL(V)$ contains $\varphi([\Delta,\Delta])$. The group $[\Delta,\Delta]$ maps onto $\mathcal H(k)$, $k$ the residue field of $K$, because $\Delta\to\mathcal H(k)$ is surjective and $\mathcal H(k)$ is perfect for $w\ge5$. A $G_F$-stable lattice in $V$ is stable under $\varphi(\Delta)$, after extending scalars to contain the scalar factors above. Indeed $\gamma$ acts invertibly on the lattice and $\det\varphi(\delta)=1$, so the intervening scalar is a unit. Over an unramified splitting extension the hyperspecial model is split. Its standard module (or its dual under the choice of identification) supplies a lattice whose reduction on $\mathcal H(k)$ is the natural absolutely irreducible module, up to duality and field embedding. Independence of the semisimplified reduction from the lattice gives the same irreducibility on our lattice. This representation is absolutely irreducible of dimension $d$, so the reduction itself is irreducible; the kernel of $\Delta\to\mathcal H(k)$ is a normal pro-$w$ subgroup, so it acts trivially on it, and the image of $[\Delta,\Delta]$ in $\GL(\overline V)$ is $\mathcal H(k)$ in its standard representation. Finally, a perfect subgroup of the image of $G_F$ is contained in the image of $G_{F(\zeta_w)}$.
\end{proof}

\subsection{Weights and roots}
We use two elementary facts about a faithful representation $V$ of a connected reductive group $G$ over an algebraically closed field of characteristic zero, with maximal torus $T$.
\begin{itemize}
\item[(W1)] For a root $\alpha$ and a weight $\lambda$ of $V$, the weights of the form $\lambda+j\alpha$ form an unbroken string $-q\le j\le p$ with $q-p=\langle\lambda,\alpha^\vee\rangle$, and the root subgroup $U_\alpha$ maps $V_\lambda$ into $\bigoplus_{j\ge0}V_{\lambda+j\alpha}$.
\item[(W2)] Every root is the difference of two weights of $V$. Indeed, since $V$ is faithful there is a weight $\lambda$ with $\langle\lambda,\alpha^\vee\rangle\ne0$, and by (W1) $\lambda-\alpha$ or $\lambda+\alpha$ is a weight.
\end{itemize}

\begin{lem}[Blocks, type $A$]\label{lem:blockA}
Let $G'\subset\GL(V)$ be a connected semisimple group with maximal torus $T'$, $\dim V=m+n$, with $m,n\ge2$ not both equal to $2$. Suppose that the weights of $T'$ in $V$ are $e_1,\dots,e_m,f_1,\dots,f_n$, and that the linear relations between them are the consequences of $\sum_ie_i=0$ and $\sum_jf_j=0$. Then $V_e=\bigoplus_iV_{e_i}$ and $V_f=\bigoplus_jV_{f_j}$ are $G'$-stable, and $G'=\SL(V_e)\times\SL(V_f)$.
\end{lem}
\begin{proof}
A linear relation between the weights has equal coefficients on the $e_i$ and equal coefficients on the $f_j$. We call this (R). By (W2) a root is of one of the forms $e_i-e_k$, $f_j-f_l$, $\pm(e_i-f_j)$. Suppose that $\alpha=e_i-f_j$ is a root and let $c=\langle e_i,\alpha^\vee\rangle$. The reflection $s_\alpha$ permutes the weights, so $s_\alpha(e_i)=(1-c)e_i+cf_j$ is a weight. By (R), using $m,n\ge2$, this is only possible if $c=0$ or $c=1$.

If $c=0$, in the $\alpha$-string through $e_i$ we have $p=q$, and $q\ge1$ because $e_i-\alpha=f_j$ is a weight. Hence $e_i+\alpha=2e_i-f_j$ is a weight, which contradicts (R).

If $c=1$, then $s_\alpha(e_i)=f_j$. By symmetry we may assume $m\ge3$. For $k\ne i$ the weight $s_\alpha(e_k)$ is of the form $e_k-c'(e_i-f_j)$, and by (R) and $m\ge3$ this forces $c'=0$. So $s_\alpha$ fixes $e_k$ for $k\ne i$, hence it fixes $e_i=-\sum_{k\ne i}e_k$, a contradiction.

Therefore all roots are of the form $e_i-e_k$ or $f_j-f_l$, and by (W1) the root subgroups preserve $V_e$ and $V_f$. So does $T'$, and $G'$ is generated by $T'$ and the root subgroups. Thus $G'\subset\SL(V_e)\times\SL(V_f)$, and it contains the maximal torus $T'$ of this group, since the weights span a space of dimension $m+n-2$. Its roots form a closed subsystem of rank $m+n-2$ of the root system of type $A_{m-1}\times A_{n-1}$. A closed subsystem of a sum is the sum of its intersections with the summands, and a closed subsystem of $A_{k-1}$ corresponds to a partition of the $k$ indices and has rank $k-t$ for a partition into $t$ parts. Full rank therefore forces one part. So it is the whole system.
\end{proof}

\begin{lem}[Blocks, type $C$]\label{lem:blockC}
Let $G'\subset\GL(V)$ be a connected semisimple group with maximal torus $T'$, $\dim V=2M$. Suppose that the weights of $T'$ in $V$ are $\pm\eps_1,\dots,\pm\eps_M$, where $\eps_1,\dots,\eps_M$ is a basis of $X(T')\otimes\Q$. Then there are a partition $\{1,\dots,M\}=\bigsqcup_jI_j$ and a decomposition $G'=\prod_jH_j$ into connected semisimple normal subgroups such that:
\begin{enumerate}
\item $V_j=\bigoplus_{i\in I_j}(V_{\eps_i}\oplus V_{-\eps_i})$ is an irreducible representation of $G'$, on which $H_k$ acts trivially for $k\ne j$ and $H_j$ acts faithfully, and $V=\bigoplus_jV_j$;
\item the roots of $H_j$ are of the form $\pm2\eps_i$ or $\pm\eps_i\pm\eps_k$ with $i,k\in I_j$;
\item the Weyl group of $H_j$ permutes the pairs $\{\pm\eps_i\}$, $i\in I_j$, and its image in the symmetric group of $I_j$ is the whole group;
\item if $V_j$ carries a non-degenerate alternating form invariant under $H_j$, then $H_j$ is the symplectic group $\Sp(V_j)$ of this form.
\end{enumerate}
\end{lem}
\begin{proof}
Since the weights have multiplicity one, $V$ is a direct sum of pairwise non-isomorphic irreducible representations $V_j$. The sum of the weights of $V_j$ is zero because $G'$ is semisimple, and the $\eps_i$ are independent, so the set of weights of $V_j$ is $\{\pm\eps_i:i\in I_j\}$ for a subset $I_j$. Let $H_j$ be the image of $G'$ in $\GL(V_j)$. Its rank is at most $|I_j|$, and $G'\subset\prod_jH_j$ has rank $M=\sum_j|I_j|$ and maps onto each $H_j$. Each simple ideal of the Lie algebra of $G'$ maps injectively or trivially to that of each $H_j$, and comparing ranks we see that it maps non-trivially to exactly one of them. Hence $G'=\prod_jH_j$ and $\mathrm{rk}\,H_j=|I_j|$. This proves (1), and (2) follows from (W2).

(3) Define a graph on $I_j$ by joining $i\ne k$ if some $\pm\eps_i\pm\eps_k$ is a root. If the graph were disconnected, the sum of the weight spaces belonging to one component would be a proper invariant subspace. Indeed, (W1) and (2) show that no root subgroup can carry a weight between components. Thus the graph is connected. Every Weyl reflection acts as a signed permutation on the $\eps_i$. For a root $\pm\eps_i\pm\eps_k$ its difference from the identity has rank one and image the line through that root, so it interchanges the two indicated pairs and fixes the others. The transpositions along the edges of a connected graph generate the symmetric group.

(4) Let $s=|I_j|$. The group $H_j$ is contained in $\Sp(V_j)$ and contains a maximal torus of it, so its roots form a closed subsystem $\Phi$ of the root system $C_s=\{\pm2\eps_i,\pm\eps_i\pm\eps_k\}$, of rank $s$. Suppose that $\Phi$ contains no root $\pm2\eps_i$. Since $(\eps_i+\eps_k)+(\eps_i-\eps_k)=2\eps_i$ and $\Phi$ is closed, for each edge $\{i,k\}$ exactly one of $\eps_i+\eps_k$, $\eps_i-\eps_k$ is, up to sign, in $\Phi$. Changing the signs of some of the $\eps_i$ along a spanning tree we may assume that the roots on the tree are of the form $\pm(\eps_i-\eps_k)$, and then, by closedness, $\Phi$ contains $\pm(\eps_i-\eps_k)$ for all $i\ne k$ and nothing else. Its rank is $s-1$, a contradiction. So $\Phi$ contains some $2\eps_i$, hence all of them by (3). Then the Weyl group contains all the sign changes, and together with one root $\pm\eps_i\pm\eps_k$ on each edge and (3) we get $\Phi=C_s$ if $s\ge2$; for $s=1$ this is clear. Hence $H_j=\Sp(V_j)$.
\end{proof}

\begin{lem}[Blocks, mixed type]\label{lem:blockM}
Let $G'\subset\GL(V)$ be a connected semisimple group with maximal torus $T'$, $\dim V=2a+n$, $a\ge1$, $n\ge3$. Suppose that the weights of $T'$ in $V$ are $\pm\eps_1,\dots,\pm\eps_a,f_1,\dots,f_n$, with $\sum_jf_j=0$ and $\eps_1,\dots,\eps_a,f_1,\dots,f_{n-1}$ linearly independent. Then $V_\eps=\bigoplus_i(V_{\eps_i}\oplus V_{-\eps_i})$ and $V_f=\bigoplus_jV_{f_j}$ are $G'$-stable, and the image of $G'$ in $\GL(V_f)$ is $\SL(V_f)$.
\end{lem}
\begin{proof}
The spans of the $\eps_i$ and of the $f_j$ meet in $0$, and the relations between the $f_j$ have equal coefficients. By (W2) a root not of the form $\pm\eps_i\pm\eps_k$, $\pm2\eps_i$ or $f_j-f_l$ is, up to sign, of the form $\alpha=\eta-f_j$ with $\eta=\pm\eps_i$. Suppose that such an $\alpha$ is a root and let $c=\langle\eta,\alpha^\vee\rangle$. The weight $s_\alpha(\eta)=(1-c)\eta+cf_j$ is of the form $\pm\eps_k$ only if $c=0$, and of the form $f_l$ only if $c=1$. If $c=0$, the $\alpha$-string through $\eta$ contains $\eta-\alpha=f_j$, hence also $\eta+\alpha=2\eta-f_j$, which is not a weight. If $c=1$, then $s_\alpha(\eta)=f_j$ and $s_\alpha(-\eta)=-f_j$ is a weight; it is in the span of the $f_l$, so it is some $f_l$, and $f_j+f_l=0$, which is impossible for $n\ge3$.

Hence every root is supported on one of the two families of weights. By (W1) the root subgroups preserve $V_\eps$ and $V_f$, and a root subgroup of one family acts trivially on the space of the other. The image of $G'$ in $\GL(V_f)$ is a connected semisimple subgroup of $\SL(V_f)$ containing a maximal torus, because the $f_j$ span a space of dimension $n-1$ and the rank of $G'$ is $a+n-1$; we conclude as in Lemma~\ref{lem:blockA}.
\end{proof}

\section{Proof of Theorems~\ref{thm:A} and \ref{thm:mixed}}

Let $D\subset\Gm^2$ be the Zariski closure of the image of $(\det\rho,\det\sigma)$.

\begin{lem}\label{lem:connA}
$\G_p=\{(A,B)\in\GL_m\times\GL_n:(\det A,\det B)\in D\}$. It is connected, with derived group $\SL_m\times\SL_n$ and centre of dimension $1$.
\end{lem}
\begin{proof}
The derived group of $\G_p^\circ$ maps onto $\SL_m$ and $\SL_n$, which have no isomorphic simple quotients because $m\ne n$, so it is $\SL_m\times\SL_n$. Hence $\G_p$ is the preimage of $D$ under the determinants, and it is connected because $D$ is.
\end{proof}

By Theorem~\ref{thm:serre}(1), $\G_\ell$ is connected for all $\ell$. Fix $\ell$, and let $M_\ell$ be the set of places $v\notin S$, $v\nmid p\ell$, for which the conclusion of Theorem~\ref{thm:tori} holds for both $p$ and $\ell$; it has density one. For $v\in M_\ell$ the roots of $P_v$ are simple, since the weights on the maximal torus at $p$ are distinct. The roots of $Q_v$ are $m$ of them, and we call them $\alpha_{v,1},\dots,\alpha_{v,m}$ and the others $\beta_{v,1},\dots,\beta_{v,n}$.

\emph{Step 1. The semisimple torus.}
Choose one of $\det\rho$ and $\det\sigma$ with infinite image, and denote it by $\psi_p$. Such a choice exists since $D$ has dimension one. The character $\psi_p$ is de Rham above $p$ and unramified outside finitely many places. It is therefore the $p$-adic realization of an algebraic Hecke character with a compatible family of realizations $\psi_\lambda$ \cite[Appendix~A.2]{BLGGT}. Let $L/E$ be a finite Galois extension containing its values at unramified Frobenius elements, and write $u_v\in L^\times$ for these values. We omit the finitely many places at which the character is ramified.

Consider the system $R_\lambda\oplus\psi_\lambda$ over $L$. At the place determined by $\imath_p$ its monodromy group is the graph of a character of $\G_p$. By Theorem~\ref{thm:serre}, at every coefficient embedding its monodromy group is connected and has the same rank as $\G_\ell$. Projection onto $\G_\ell$ is surjective with kernel in the last factor $\Gm$, so equality of ranks makes the kernel finite. It therefore identifies rational character spaces of corresponding maximal tori. For $v\in M_\ell$ this identification is compatible with evaluation at Frobenius. The augmented Frobenius is semisimple and the closure of its powers projects onto $T_{v,\ell}$, so its identity component is a maximal torus. The element centralizes this torus and therefore lies in it. Equivalently, adjoining $u_v$ to $\Gamma_v$ does not change $\Gamma_v\otimes\Q$.

For $s=p,\ell$ let $K_s\subset\Gamma_v\otimes\Q$ be the space of characters trivial on $(T_{v,s}\cap\G_s^\der)^\circ$. This space has dimension one by Lemma~\ref{lem:connA} and Theorem~\ref{thm:serre}. The last coordinate of the augmented system is trivial on its derived group and has value $u_v$ at Frobenius. This value has infinite order, since at $p$ the character $\psi_p$ has infinite image and the Frobenius powers are dense in a maximal torus. Thus $K_\ell=\Q u_v=K_p$. In $(\Gamma_v\otimes\Q)/K_p$ the weights of the derived torus are consequently the images of the same roots of $P_v$ at both primes. At $p$ its two families of weights $e_i,f_j$ satisfy the hypotheses of Lemma~\ref{lem:blockA}.

\emph{Step 2: the decomposition.} By Lemma~\ref{lem:blockA}, applied to $\G_\ell^\der$ and $T^{\mathrm{ss}}_{v,\ell}$, the sum $\rho_\ell$ of the eigenspaces of $R_\ell(\Frob_v)$ for the $\imath_\ell(\alpha_{v,i})$ and the sum $\sigma_\ell$ of the other eigenspaces are stable under $\G_\ell^\der$, and $\G^\der_\ell=\SL(\rho_\ell)\times\SL(\sigma_\ell)$. They are stable under the centre of $\G_\ell$, which is contained in $T_{v,\ell}$. So they are $\G_\ell$-stable, irreducible, of different dimensions, and they are the only proper non-zero stable subspaces. Therefore the decomposition does not depend on $v\in M_\ell$, and
\begin{equation}\label{eq:comp}
\text{the characteristic polynomial of }\rho_\ell(\Frob_v)\text{ is }\imath_\ell(Q_v)\qquad\text{for all }v\in M_\ell.
\end{equation}
This proves (1).

\emph{Step 3. Rationality.}
For $v\in M_\ell$ the group $\Gal(\Qbar/E)$ acts on $\Gamma_v$ by permuting the roots of $P_v$. To see that it preserves $K_p$, fix $\tau\in\Gal(\Qbar/E)$ and apply Step~1 to the augmented system with coefficient embedding $\imath_p\circ\tau$. Its first coordinate is the same $R_p$, since $\tau$ fixes $E$. Its last coordinate, transferred back by $\imath_p^{-1}$, has value $\tau(u_v)$ and is trivial on the derived group. The projection again has finite kernel, so $\tau(u_v)\in K_p$. Thus the action descends to $(\Gamma_v\otimes\Q)/K_p$. The two minimal nonempty sets of weights with sum zero are $\{e_1,\ldots,e_m\}$ and $\{f_1,\ldots,f_n\}$. Their cardinalities differ, so each set is preserved. The corresponding roots of $P_v$ are distinct and map to distinct weights. Hence $Q_v\in E[x]$, and \eqref{eq:comp} proves~(2).

\emph{Step 4: potential automorphy.} Assume (a) or (b), and choose a prime $w$, unramified in $F$ and not below $S$, with $w\ge\max(2(N+1),h_2-h_1+2)$ and such that the image of $R_w$ is hyperspecial. By Lemma~\ref{lem:res} the restriction of $\overline\rho_w$ to $G_{F(\zeta_w)}$ is absolutely irreducible. The representation $\rho_w$ is crystalline above $w$ with Hodge--Tate weights in $[h_1,h_2]$.

In case (a), by \eqref{eq:comp} for $\ell=w$ and for $\ell=p$, the characters $\det\rho_w$ and $\det\rho$ have the same values at $\Frob_v$ for $v$ in a set of density one. Both are de Rham, hence attached to algebraic Hecke characters, which therefore coincide. So $\det\rho_w(c)=-1$, and the Hodge--Tate weights of $\rho_w$ with respect to any embedding have sum $k$, which is odd: they are distinct.

In case (b), $\rho_w$ is regular because $R_w$ is. Let $\langle\ ,\ \rangle$ be a pairing on $R_w$ as in the definition of a totally odd polarized representation. It induces a $G_F$-equivariant map from $\sigma_w^c$ to $\rho_w^\vee\otimes\mu_w$, which is zero because these are irreducible of different dimensions. Hence $\rho_w$ and $\sigma_w$ are orthogonal, the restriction of the pairing to $\rho_w$ is non-degenerate, and $(\rho_w,\mu_w)$ is a totally odd polarized representation.

In both cases $w$ is unramified in $F$, $\zeta_w\notin F$, and the crystalline weights lie in an interval of length at most $w-2$. By \cite[Lemma~1.4.3, Theorem~4.5.1, Corollary~4.5.2 and Theorem~5.5.1]{BLGGT}, $\rho_w$ is potentially automorphic and is a member of a strictly compatible system $\cS$ of representations of $G_F$.

\emph{Step 5: conclusion.} For every $\ell$, the member of $\cS$ at the place induced by $\imath_\ell$ and $\rho_\ell$ are semisimple and have the same characteristic polynomials at $\Frob_v$ for $v$ in a set of density one, by \eqref{eq:comp} applied to $w$ and to $\ell$. Hence they are isomorphic. In particular $\rho$ is the $p$-adic member of $\cS$, so it is potentially automorphic, and $\{\rho_\ell\}$ is $\cS$. \qed

\subsection{The mixed case}
We prove Theorem~\ref{thm:mixed}. Let $D$ be the Zariski closure of the image of $(\nu,\det\sigma)$. As in Lemma~\ref{lem:connA},
\[\G_p=\{(A,B)\in\GSp_{2a}\times\GL_n:(\mathrm{mult}(A),\det B)\in D\},\]
which is connected, with derived group $\Sp_{2a}\times\SL_n$ and centre of dimension $1$. So every $\G_\ell$ is connected. Fix $\ell$ and define $M_\ell$ as before. Since $\det\rho=\nu^a$, at least one block determinant has infinite image. Step~1 therefore identifies the weights of $T^{\mathrm{ss}}_{v,\ell}$ in $R_\ell$ with the images of the roots of $P_v$ in $(\Gamma_v\otimes\Q)/K_p$ for $v\in M_\ell$. The images of the roots of $Q_v$ are of the form $\pm\eps_i$, those of the other roots are the $f_j$, and they satisfy the hypotheses of Lemma~\ref{lem:blockM}, because this is so at $p$.

By Lemma~\ref{lem:blockM}, the sum $\rho_\ell$ of the eigenspaces of $R_\ell(\Frob_v)$ for the images of the roots of $Q_v$, and the sum $\sigma_\ell$ of the other eigenspaces, are stable under $\G^\der_\ell$ and under the centre, hence under $\G_\ell$, and $\G^\der_\ell$ acts on $\sigma_\ell$ through $\SL(\sigma_\ell)$. The restriction of $\sigma_\ell$ to $\G^\der_\ell$ is not self-dual, because $n\ge3$, whereas the weights of each irreducible constituent of $\rho_\ell$ sum to zero on the derived torus. Independence of the $\eps_i$ therefore forces its weights to occur in opposite pairs, each with multiplicity one, so its restriction to $\G^\der_\ell$ is self-dual. Thus $\sigma_\ell$ is the unique irreducible constituent of $R_\ell$ whose restriction to $\G^\der_\ell$ is not self-dual, and $\rho_\ell$ is the sum of the others. The decomposition does not depend on $v$, and \eqref{eq:comp} holds. This proves (1).

For (2): $\Gal(\Qbar/E)$ acts linearly on $(\Gamma_v\otimes\Q)/K_p$ by Step~3 permuting the weights, and the sets $\{\eps_i,-\eps_i\}$ are the only sets of two weights with sum zero. So the set of roots of $Q_v$ is stable, and $Q_v\in E[x]$ for $v\in M_\ell$.

For (3), fix a place $v_0\notin S$, $v_0\nmid p$, for which $P_{v_0}$ has simple roots. Such places have density one by the description of the weights at $p$. Let $K$ be a finite Galois CM field containing the normal closure of $F$, the roots of $P_{v_0}$ and all coefficients of the $P_v$. To see that $K$ exists, note that for any Weil number $x$ of weight $r$ at $v$, every complex conjugation sends $x$ to $q_v^r/x$. Thus complex conjugation is central on the normal closure of $\Q(x)$, which is CM or totally real. The coefficients of all the $P_v$ belong to the compositum of such fields and generate a finite extension of $\Q$, since they belong to $E$. Write $c_K$ for complex conjugation on $K$.

Consider the rational system
\[
 A_\ell=\eps_\ell\oplus
 \left(\bigoplus_j H^{i_j}(X_{j,\overline F},\Q_\ell)(r_j)\right)^{\mathrm{ss}}
\]
from \S\ref{ss:setting}. Full cohomology has common labelled Hodge--Tate weights by de Rham comparison, so $\{A_\ell\}$ is weakly compatible. By Chebotarev, we may choose $w$ with Frobenius $c_K$ in $K/\Q$ in the set of density one given by \cite[Proposition~5.2.2]{BLGGT} for this rational system. We take $w\ge\max(2(N+1),h_2-h_1+2)$, unramified in $F$ and different from the residue characteristics of $v_0$ and of all places in $S$. In particular $\zeta_w\notin F$. Let $D_w$ be the identity component of the monodromy group of $A_w$. After extending scalars, it maps onto $\G_w$, since $R_w$ is a subquotient and $\G_w$ is connected. Thus every irreducible constituent $U$ of $R_w$ remains irreducible for the simply connected cover of $D_w^\der$. By parts (2) and (6) of the cited proposition the image of a hyperspecial subgroup of this cover lies in $A_w(G_F)$ and acts absolutely irreducibly on the reduction of $U$. Indeed, part (6) gives residual constituents of the same dimension as $U$ in its isotypical subspace. The cover acts trivially on the summand $\eps_w$, so this subgroup acts through $A_w(G_{F(\zeta_w)})$.

Choose $j\in\Gal(\Qbar_w/\Q_w)$ inducing $c_K$ on $\imath_w(K)$. Purity gives $^jR_w\cong\eps_w^{-r}R_w^\vee$, by comparison of the Frobenius polynomials and Chebotarev. For each constituent $U$ we also have $^jU\cong\eps_w^{-r}U^\vee$. Indeed, these are constituents of the same representation, and at $v_0$ their eigenvalues agree because $j$ sends each eigenvalue $x$ to $q_{v_0}^r/x$. The spectrum at $v_0$ is simple, so distinct constituents have disjoint spectra there.

Following the argument of \cite[Lemma~1.6]{PT} at this single prime, let $c\in G_{F^+}$ be a complex conjugation, and write $U^c$ for conjugation on the source. The character $\mu_w|_{G_F}$ is a quotient of $R_w\otimes R_w^c$ by polarization. Thus $\mu_w$ is de Rham over $F$ and hence over $F^+$. At good places of $F$ it is pure of weight $2r$ by the same quotient. The classification of algebraic Hecke characters of the totally real field $F^+$ gives $\mu_w\eps_w^r$ of finite order, as in \cite[Lemma~1.3]{PT}. It follows that the Hodge--Tate weights of $\mu_w(U^c)^\vee$ at an embedding $\tau:F\hookrightarrow\Qbar_w$ are those of $^j(U^c)$ at $\tau$, namely those of $U$ at $j^{-1}\tau c=\tau$. Both $U$ and $\mu_w(U^c)^\vee$ are constituents of $R_w$. Regularity forces them to coincide, so the ambient pairing restricts to a nondegenerate totally odd polarization on each constituent. Its symmetry sign is inherited by restriction.

Each constituent is regular and crystalline above $w$, and potentially diagonalizable by \cite[Lemma~1.4.3]{BLGGT}. Applying \cite[Theorems~4.5.1 and~5.5.1]{BLGGT} to the constituents gives strictly compatible systems, each of which restricts over a finite Galois CM extension to the system of a regular algebraic polarized cuspidal automorphic representation. Their direct sum equals $R_\ell$ at every $\ell$, by compatibility and Chebotarev. At $w$ there are at least two constituents by (1), and at $p$ there are exactly two. Thus there are exactly two systems, irreducible at $p$, with members $\rho$ and $\sigma$. The system containing $\sigma_w$ has the Frobenius polynomials of $\sigma_\ell$ on a set of density one for each $\ell$, by (2) and division into $P_v$, so its members are $\sigma_\ell$. The other system has members $\rho_\ell$. This proves (3). \qed

\section{Proof of Theorem~\ref{thm:B}}

Throughout this section we are in the situation of Theorem~\ref{thm:B}. Put $N=2M$, $M=a+b$.

\subsection{Rigidity at $p$}

\begin{lem}\label{lem:sympl}
Let $R$ be the semisimplification of a finite-dimensional representation of a group carrying a perfect alternating pairing with multiplier $\mu$, and let $V$ be an irreducible constituent of multiplicity one with $V\cong V^\vee\otimes\mu$. Then $V$ carries a perfect alternating pairing with multiplier $\mu$.
\end{lem}
\begin{proof}
Let $L$ be a maximal isotropic stable subspace. The constituents of $L$ and of the quotient by $L^\perp$ correspond to each other by $U\mapsto U^\vee\otimes\mu$, so $V$, having multiplicity one, is a constituent of $L^\perp/L$. This space has no isotropic stable subspace, hence it is semisimple and the pairing is non-degenerate on each irreducible summand.
\end{proof}

\begin{lem}\label{lem:Gp}
The representations $\rho$ and $\sigma$ are symplectic with multiplier $\eps_p^{-r}$, and
\[\G_{p}\otimes\Qbar_p=H:=\{(A,B)\in\GSp_{2a}\times\GSp_{2b}:\ \mathrm{mult}(A)=\mathrm{mult}(B)\}.\]
This group is connected, with derived group $\Sp_{2a}\times\Sp_{2b}$. Hence $\G_\ell$ is connected for every $\ell$.
\end{lem}
\begin{proof}
Put $\mu=\eps_p^{-r}$. As $R_p\cong R_p^\vee\otimes\mu$ and the dimensions of $\rho$ and $\sigma$ differ, $\rho\cong\rho^\vee\otimes\mu$ and $\sigma\cong\sigma^\vee\otimes\mu$. By Lemma~\ref{lem:sympl} both are symplectic with multiplier $\mu$. The derived group of $\G_p^\circ$ maps onto $\Sp_{2a}$ and onto $\Sp_{2b}$, which have no isomorphic simple quotients because $a\ne b$, so it is $\Sp_{2a}\times\Sp_{2b}$. Therefore $\G_p\subset H$, the kernel of the multiplier on $H$ is contained in $\G_p$, and the image of $\mu$ is Zariski dense in $\Gm$ because $r\ne0$. Hence $\G_p=H$. The group $H$ is generated by $\Sp_{2a}\times\Sp_{2b}$ and the homotheties, so it is connected. The last assertion is Theorem~\ref{thm:serre}(1).
\end{proof}

\begin{lem}[Rigidity]\label{lem:rigid}
Let $K$ be a number field and let $R$ be a semisimple $\overline{\Q}_\ell$-representation of $G_K$ with connected algebraic monodromy group $H$. Suppose that the weights of $R$ on a maximal torus of $H$ are distinct and that the weights of each irreducible summand $B_i$ form a single Weyl orbit. Let $S$ be a semisimple representation of $G_K$ over $\overline{\Q}_\ell$. Assume that both representations are unramified at almost all places and that the characteristic polynomial of $S(\Frob_v)$ divides that of $R(\Frob_v)$ on a set of places of density one. Then $S$ is isomorphic to a sum of distinct $B_i$.
\end{lem}
\begin{proof}
Let $D$ be the Zariski closure of the joint image of $(S,R)$. Divisibility of monic polynomials is closed, so Chebotarev gives the same divisibility for every element of $D$. The image of $D^\circ$ in $H$ is $H$, since $H$ is connected. Choose a maximal torus $T$ of $D^\circ$. Its image is a maximal torus of $H$, and the map on Weyl groups is surjective. Here $D^\circ$ is reductive by semisimplicity, and its Lie algebra maps onto that of $H$ as a direct sum of its kernel and a complementary ideal.

On $T$, factor the characteristic polynomials into linear factors over the function field of $T$. The weights of $S$ form a subset of the distinct weights of $R$. This subset is invariant under the Weyl group of $D^\circ$, so it is the union of the weights of $B_i$ for $i$ in some set $J$. Equality of characters on $T$ gives $S|_{D^\circ}\cong\bigoplus_{i\in J}B_i|_{D^\circ}$.

Let $G_L$ be the inverse image of $D^\circ$ in $G_K$. Since $R(G_L)$ is Zariski dense in $H$, the $B_i|_{G_L}$ are irreducible and pairwise nonisomorphic. Each of their isotypic subspaces in $S$ is $G_K$-stable, because $B_i$ extends to $G_K$. By Schur's lemma its action is $B_i\otimes\chi_i$ for a character of $\Gal(L/K)$. If $\zeta\ne1$ is a value of $\chi_i$, a positive density of Frobenius elements take this value. Divisibility then puts their images under $R$, outside a set of density zero, in the closed subset of $H$ on which the characteristic polynomial of $\zeta B_i$ divides that of $R$. This subset is proper. Indeed, fix a weight $\lambda$ of $B_i$. On a maximal torus a generic element $t$ satisfies $\zeta\lambda(t)\ne\mu(t)$ for every weight $\mu$ of $R$, since none of these equalities holds identically. The Frobenius elements in a proper closed conjugacy invariant subset of the connected group $H$ have density zero. Thus all the $\chi_i$ are trivial.
\end{proof}

At $p$ the two standard factors of $H$ satisfy the hypotheses of Lemma~\ref{lem:rigid}. Its nonzero conclusions in this case are precisely $\rho$, $\sigma$, and $\rho\oplus\sigma$.

\begin{lem}\label{lem:Qp}
In the situations of Theorems~\ref{thm:A}, \ref{thm:mixed}, and \ref{thm:B}, $\imath_p(E_\rho)\subset\imath_p(E)\Q_p$. In particular $\imath_p(E_\rho)\subset\Q_p$ when $E=\Q$.
\end{lem}
\begin{proof}
Every automorphism of $\Qbar_p$ fixing $E_{\lambda_p}$ preserves the constituents of $R_p$. Their dimensions distinguish them in Theorems~\ref{thm:A} and~\ref{thm:B}. In Theorem~\ref{thm:mixed} the unique constituent whose restriction to the derived group is self-dual is $\rho$, even when $2a=n$. Thus every such automorphism fixes the Frobenius polynomials of $\rho$.
\end{proof}

\subsection{The structure of $\G_\ell$}\label{ss:struct}
At $p$, the weights of a maximal torus of $\Sp_{2a}\times\Sp_{2b}$ in $\rho\oplus\sigma$ are $\pm\eps_1,\dots,\pm\eps_M$, with $\eps_i$ a basis of the character group. By Theorem~\ref{thm:serre}(2) the same holds for $T^{\mathrm{ss}}_\ell$ and $R_\ell$, for every $\ell$, and Lemma~\ref{lem:blockC} applies to $\G^\der_\ell$: we get blocks $V_j$, with index sets $I_j$, and factors $H_j$. Since $\G_\ell$ is connected, each $V_j$ is a subrepresentation of $R_\ell\otimes\Qbar_\ell$; the blocks are pairwise non-isomorphic, and
\begin{equation}\label{eq:two}
\text{the subrepresentations of $R_\ell\otimes\Qbar_\ell$ are the sums of blocks.}
\end{equation}
Each $V_j$ is the only constituent on which $H_j$ acts non-trivially, so $V_j\cong V_j^\vee\otimes\eps_\ell^{-r}$, and by Lemma~\ref{lem:sympl} $V_j$ carries a perfect alternating pairing with multiplier $\eps_\ell^{-r}$. By Lemma~\ref{lem:blockC}(4),
\begin{equation}\label{eq:sp}
\G^\der_\ell\otimes\Qbar_\ell=\prod_j\Sp(V_j).
\end{equation}
The eigenvalues of a semisimple element $g$ of $\G_\ell$ come in $M$ pairs $\{x_i,\mathrm{mult}(g)/x_i\}$, indexed by $i$ once a maximal torus containing $g$ is chosen, and $V_j$ contains the eigenspaces of the pairs with $i\in I_j$.

\begin{lem}\label{lem:blockprops}
Let $w\in\cW$ and let $V_j\subset R_w\otimes\Qbar_w$ be a block such that $|I_j|=1$ or $\cR$ is regular. Then $V_j$ is potentially automorphic and is a member of a strictly compatible system of representations of $G_F$.
\end{lem}
\begin{proof}
The representation $V_j$ is symplectic with multiplier $\eps_w^{-r}$, and $r$ is odd, so it is totally odd polarized. It is crystalline above $w$, and regular: by hypothesis, or, when $\dim V_j=2$, because its two Hodge--Tate weights at each embedding have sum $r$, which is odd. It is potentially diagonalizable by \cite[Lemma 1.4.3]{BLGGT}, and $\overline V_j|_{G_{F(\zeta_w)}}$ is absolutely irreducible by \eqref{eq:sp} and Lemma~\ref{lem:res}. As $w\ge2(N+1)$, the assertion follows from \cite[Corollary~4.5.2 and Theorem~5.5.1]{BLGGT}, as in Step 4 of the proof of Theorem~\ref{thm:A}.
\end{proof}

\subsection{Proof of $(1)\Rightarrow(5)$ and $(2)\Rightarrow(3)\Rightarrow(4)$}
Assume (1) and choose a field $F'/F$ over which $\rho$ is automorphic. The associated automorphic system over $F'$ has $p$-adic member $\rho|_{G_{F'}}$. Its Frobenius polynomials therefore divide those of $R_\ell|_{G_{F'}}$ at good places, by compatibility over $F'$. For each $\ell$ the monodromy of $R_\ell|_{G_{F'}}$ is still $\G_\ell$, by connectedness. Its standard symplectic blocks each have a single Weyl orbit of weights. Lemma~\ref{lem:rigid} embeds the automorphic $\ell$-adic member as a sum of these blocks. This is a $G_F$-stable subspace of dimension $2a$, giving (5) at every $w\in\cW$. Below, (5) will produce a strictly compatible system over $F$.

For $(2)\Rightarrow(3)$ the common Frobenius polynomials have coefficients in a number field. The finitely many additional $Q_v$ in the definition of $E_\rho$ have algebraic coefficients, so adjoining them still gives a number field. For $(3)\Rightarrow(4)$ choose $w\in\cW$ splitting completely in the normal closure of $E_\rho$. Such primes have positive density before intersecting with $\cW$.

\subsection{Proof of $(4)\Rightarrow(5)$}
Let $w\in\cW$ and $\imath_w$ with $\imath_w(E_\rho)\subset\Q_w$. We keep the notation of \S\ref{ss:struct} for $\ell=w$.

\begin{lem}\label{lem:U}
There is a non-empty open subset $U$ of $R_w(G_F)$, stable under conjugation, such that every $g\in U$ is regular semisimple and has the following property: if $J$ is a set of pairs of eigenvalues of $g$ whose union is stable under $\Gal(\Qbar_w/\Q_w)$, then the sum of the eigenspaces of the pairs in $J$ is a sum of blocks.
\end{lem}
\begin{proof}
By \eqref{eq:sp} the group $\G_w^\der$ is a form of $\prod_j\Sp(V_j)$; it is simply connected, so it is $\G_w^{\mathrm{sc}}$, and it is unramified. Over $\Qbar_w$ the blocks carry the same multiplier and their product of symplectic groups is the entire kernel of the multiplier in the product of their similitude groups with common multiplier. The image of $\eps_w^{-r}$ is infinite. Thus $\G_w$ equals this full group over $\Qbar_w$. Multiplication by the scalar torus identifies $\G_w$ over $\Q_w$ with $(\G_w^\der\times\Gm)/\mu_2$, where the diagonal kernel is generated by $(-1,-1)$. This central quotient of the unramified model has a reductive model over $\Z_w$ since $w$ is odd. Let $T_0$ be a maximal torus contained in a Borel subgroup defined over $\Q_w$; the Frobenius element acts on $X(T_0)$ through an automorphism $\phi_0$ of the based root datum. As symplectic groups have no outer automorphisms, $\phi_0$ is a permutation of isomorphic factors, and it induces a permutation $\pi_0$ of $\{1,\dots,M\}$ which permutes the sets $I_j$. For every $x$ in the Weyl group $W$ there is a maximal torus $T_x$ of $\G_w$ defined over $\Q_w$, split over $\Q_w^{\mathrm{nr}}$, on whose character group the Frobenius acts as $x\phi_0$, with respect to an identification $X(T_x)\cong X(T_0)$ induced by conjugation; this follows from Lang's theorem applied to a reductive model over $\Z_w$ \cite{DeB06}. By Lemma~\ref{lem:blockC}(3), $W$ induces on $\{1,\dots,M\}$ the full group $\prod_j\mathrm{Sym}(I_j)$. Consider an orbit $I_{j_1},\dots,I_{j_t}$ of $\pi_0$ on the set of blocks, with $\pi_0(I_{j_k})=I_{j_{k+1}}$ and indices modulo $t$. Let $y$ be trivial on $I_{j_2},\dots,I_{j_t}$ and equal on $I_{j_1}$ to $c\,(\pi_0^t|_{I_{j_1}})^{-1}$, where $c$ is a cycle of length $|I_{j_1}|$. Then $(y\pi_0)^t$ acts on $I_{j_1}$ as the cycle $c$, so $y\pi_0$ is transitive on $I_{j_1}\cup\dots\cup I_{j_t}$. Doing this for every orbit, we get $x\in W$ inducing $y$ such that the orbits of $y\pi_0$ on $\{1,\dots,M\}$ are unions of sets $I_j$.

Write $\Gamma=R_w(G_F)$. Its image in the adjoint group contains the projection of a hyperspecial subgroup of the simply connected cover, so its Lie algebra surjects onto the adjoint Lie algebra. The latter is semisimple, hence the Lie algebra of the commutator spans the derived Lie algebra. The multiplier $\eps_w^{-r}$ has open image in $\Z_w^\times$. Thus $\Gamma$ has full Lie algebra and is open in $\G_w(\Q_w)$, also as in~\cite{Bo80}. Hence $T_x(\Q_w)\cap R_w(G_F)$ is open in $T_x(\Q_w)$ and Zariski dense in $T_x$, and contains elements $g$ with pairwise distinct eigenvalues on $R_w$. For such $g$, the group $\Gal(\Qbar_w/\Q_w)$ permutes the pairs of eigenvalues of $g$ through the powers of $y\pi_0$. So a stable set of pairs corresponds to a union of sets $I_j$. The conjugation map from $R_w(G_F)\times(T_x(\Q_w)\cap R_w(G_F))$ to $R_w(G_F)$ is a submersion at $(1,g)$, since the torus directions and the root directions span the Lie algebra there. Thus the set $U$ of conjugates of these elements is open, and has the required property, which is invariant under conjugation by $\G_w(\Q_w)$.
\end{proof}

By the Chebotarev density theorem there is a place $v\notin S$, $v\nmid pw$, with $g=R_w(\Frob_v)\in U$. The eigenvalues of $g$ are the images under $\imath_w$ of the roots of $P_v$, which are simple. The roots of $Q_v$ are $2a$ of them, and they are stable under $x\mapsto q_v^r/x$ because $\rho$ is symplectic with multiplier $\eps_p^{-r}$; so they form $a$ pairs of eigenvalues of $g$. By hypothesis $\imath_w(Q_v)\in\Q_w[x]$, so the union of these pairs is stable under $\Gal(\Qbar_w/\Q_w)$. By Lemma~\ref{lem:U} and \eqref{eq:two}, the sum of the corresponding eigenspaces is a subrepresentation of $R_w\otimes\Qbar_w$ of dimension $2a$.

\subsection{Proof of $(5)\Rightarrow(1),(2)$}
Let $w\in\cW$ and let $\tau_w=\bigoplus_{j\in J}V_j$ be a subrepresentation of dimension $2a$ of $R_w\otimes\Qbar_w$. If $a=1$ it is a block with $|I_j|=1$. In all cases Lemma~\ref{lem:blockprops} applies to the blocks $V_j$, $j\in J$: each is potentially automorphic and a member of a strictly compatible system $\cS_j$, defined over a number field, with $V_j$ the member at the place induced by $\imath_w$. For $v$ outside a finite set, the characteristic polynomial of $\cS_j$ at $v$ divides $P_v$, because $V_j\subset R_w\otimes\Qbar_w$. Let $\rho'_j$ be the member of $\cS_j$ at the place induced by $\imath_p$; its characteristic polynomials divide the $\imath_p(P_v)$. By Lemma~\ref{lem:rigid}, and since $\dim\rho'_j\le2a<N$, $\rho'_j$ is isomorphic to $\rho$ or to $\sigma$.

If $\rho'_j\cong\rho$ for some $j\in J$, then $\rho$ is a member of $\cS_j$. This proves (2), and also (1) because over the totally real extension in Lemma~\ref{lem:blockprops} the whole system agrees with the system of the same cuspidal automorphic representation. Otherwise $\rho'_j\cong\sigma$ for all $j\in J$. Then the systems $\cS_j$, $j\in J$, have isomorphic members at $p$, hence the same characteristic polynomials, hence isomorphic members at $w$. As the blocks are pairwise non-isomorphic, $J$ has one element, and $2a=\dim V_j=2b$, which is excluded.

The same argument shows that $\tau_w$ is a single block: if $\rho'_j\cong\rho$ then $\dim V_j=2a$.

\subsection{Proof of $(5)\Leftrightarrow(7)$, and the regular case}
Let $w\in\cW$. By \eqref{eq:sp} and Lemma~\ref{lem:res} the reduction of each block of $R_w\otimes\Qbar_w$ is absolutely irreducible, so the irreducible constituents of $\overline R_w\otimes\overline{\F}_w$ are the reductions of the blocks. Hence $(7)$ says that $R_w\otimes\Qbar_w$ has a block of dimension $2a$; this implies $(5)$, and it follows from $(5)$ by the remark above.

Assume now that $\cR$ is regular. $(6)$ implies $(7')$ for all $w$, and $(7')$ implies $(5')$: a set of positive upper Dirichlet density meets $\cW$, which has Dirichlet density one, and for $w\in\cW$ the reducibility of $\overline R_w\otimes\overline\F_w$ means that there are at least two blocks. Finally assume $(5')$, so that $R_w\otimes\Qbar_w$ has at least two blocks. By Lemma~\ref{lem:blockprops} each block $V_j$ is a member of a weakly compatible system $\cS_j$, and as in the proof of $(5)\Rightarrow(1)$ the member of $\cS_j$ at $p$ is isomorphic to $\rho$ or to $\sigma$, and different blocks give different members. So there are exactly two blocks, of dimensions $2a$ and $2b$, and $(5)$ holds.

\subsection{Proof of $(2)\Rightarrow(6)$}
Let $\cS$ be a weakly compatible system, defined over a number field $M_0\subset\Qbar$ that we may assume Galois over $\Q$, whose member at the place induced by $\imath_p$ is $\rho$. Its characteristic polynomials are the $Q_v$.

\emph{Rationality.} For $s\in\Gal(M_0/\Q)$ the conjugate ${}^s\cS$ is a weakly compatible system \cite[\S5.1]{BLGGT} with characteristic polynomials $s(Q_v)$, which divide $s(P_v)=P_v$. By Lemma~\ref{lem:rigid} its member at the place induced by $\imath_p$, of dimension $2a$, is isomorphic to $\rho$, so $s(Q_v)=Q_v$ for all $v$ outside the finite exceptional set of $\cS$. Hence $Q_v\in\Q[x]$ for these $v$. We write $S_\ell$ for the member of $\cS$ at the place induced by $\imath_\ell$; it is a representation over $\Qbar_\ell$ whose characteristic polynomials at Frobenius elements are rational.

For each $\ell$, the characteristic polynomials of $S_\ell$ divide those of $R_\ell$ on a set of places of density one. The connected group $\G_\ell$ satisfies the hypotheses of Lemma~\ref{lem:rigid} by \eqref{eq:sp}. Indeed, all the torus weights are distinct and the weights on each standard symplectic block form one Weyl orbit. It follows directly that $S_\ell$ is isomorphic to a sum of blocks in $R_\ell$. Take this sum for $\rho_\ell$ and the sum of the other blocks for $\sigma_\ell$. At $p$ we recover $\rho$. Finally, (2) implies (5) by the implications already proved, so $\rho$ is also a member of the strictly compatible system produced in the proof of $(5)\Rightarrow(1),(2)$. That system has the same characteristic polynomials as $\cS$, hence the same semisimple members, and $\{\rho_\ell\}$ is strictly compatible. This proves (6) and completes the proof of Theorem~\ref{thm:B}. \qed

\section{Remarks}

\begin{rem}[The case of $H^i$]\label{rem:Hi}
Let $F$ be totally real, $R_\ell=H^i(X_{\overline F},\Q_\ell)^{\mathrm{ss}}$, and suppose $R_p\otimes\Qbar_p=\rho\oplus\sigma$ with $\rho$, $\sigma$ irreducible of different dimensions. By Poincar\'e duality and the hard Lefschetz theorem, $H^i$ carries a perfect pairing with multiplier $\eps_\ell^{-i}$, alternating if $i$ is odd and symmetric if $i$ is even. Each of $\rho$, $\sigma$ is self-dual up to twist, and by the argument of Lemma~\ref{lem:sympl} the pairing is non-degenerate on both. So $\rho$ and $\sigma$ are symplectic if $i$ is odd and orthogonal if $i$ is even. If $i$ is even and $\dim\rho=2$, then $\rho$ is induced from a character. Thus for a two-dimensional summand of a complete cohomology group, with Zariski dense image in $\GL_2$, the situation of Theorem~\ref{thm:B} with $a=1$ is the only one, as soon as the image of $\sigma$ is as large as possible.
\end{rem}

\begin{rem}[Why the symplectic case is different]
If $R_w$ is absolutely irreducible at a set of primes of positive density, then (6) fails. Hence $E_\rho$ has infinite degree over $\Q$ and admits no embedding in $\Q_w$ for any $w\in\cW$, although $\imath_p(E_\rho)\subset\Q_p$ by Lemma~\ref{lem:Qp}. Each coefficient of $Q_v$ has bounded degree, since it lies in the splitting field of the degree $N$ polynomial $P_v\in\Q[x]$. The issue is whether the field generated by all these coefficients has finite degree.
\end{rem}

\begin{rem}[One prime is enough]
Condition (4) of Theorem~\ref{thm:B} asks for one embedding under which all $Q_v$ have coefficients in a single $\Q_w$, with $w\in\cW$. The theorem shows that this local condition already implies (3). If $p$ itself is unramified in $F$, large with respect to the Hodge--Tate weights and not below $S$, and $\overline\rho$ has large image, then \cite{BLGGT} applies directly to $\rho$. The interest of the theorem is for the primes $p$ where this fails.
\end{rem}

\begin{rem}[Variants]
(a) The same proof gives Theorem~\ref{thm:A}(1)--(2) for a sum $R_p=\bigoplus_k\rho_k$ of representations of pairwise different dimensions $m_k\ge2$ with connected monodromy, derived group $\prod_k\SL_{m_k}$ and centre of dimension one: in Lemma~\ref{lem:blockA} the argument excludes the roots mixing two families of weights. Allowing two blocks of dimension $2$ requires further information, because $\SL_2\times\SL_2$ and $\Sp_4$ have the same formal character; this is the first case of the phenomenon studied in Theorem~\ref{thm:B}.

(b) When $m=n\ge3$, suppose explicitly that $\G_p$ is connected with derived group $\SL_m\times\SL_m$ acting on the two standard summands and with centre of dimension one. Lemma~\ref{lem:blockA} still gives an unordered pair of irreducible summands at each prime. The argument by cardinalities in Step~3 no longer distinguishes them. Large individual projections alone also allow diagonal monodromy.

(c) In Theorem~\ref{thm:B} with $a>1$, the regularity of $\cR$ is used only in Lemma~\ref{lem:blockprops}. The implications $(2)\Rightarrow(6)$ and $(3)\Rightarrow(4)\Rightarrow(5)$ hold without it.

(d) For $i$ even the cohomology is orthogonal, and the analogous problem concerns monodromy groups $\mathrm{SO}_m\times\mathrm{SO}_n\subset\mathrm{SO}_{m+n}$. The standard weights agree for the product and the full group when at least one of $m,n$ is even. When both are odd, the product has rank one less than the full group, so even the ranks distinguish them. We do not treat it here.
\end{rem}

\subsection*{Acknowledgments}
The author used Claude, an AI model developed by Anthropic, as an assistant during the preparation of this paper: for discussing and checking the arguments, for searching and verifying the literature, and for help with writing and typesetting. All mathematical statements and proofs were checked by the author, who takes full responsibility for the content.

\end{document}